\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\K}{\mathcal K_1}\newcommand{\B}{\mathcal B}
\newcommand{\dif}{\mathop{}\!\mathrm d}

\title[Relative differential rank of two Vafa--Witten series]{Differential independence of the two rank-three Vafa--Witten flux series on the projective plane}
\author{Jouni Helminen}\date{December 19, 2026}
\begin{document}
\begin{abstract}
We study the three flux components of the rank-three Vafa--Witten partition function of the complex projective plane. Two components coincide. We prove that the other two are jointly differentially algebraically independent over the differential field generated by depth-one mock modular forms with holomorphic shadows. A pair of ordered Fourier frequencies separates the branch jump of a double Eichler integral from its direct pole. The commutator of two formally graded jumps fixes the entire lower field and translates the two finite jets in independent directions at every order. We transfer the calculation to the physical functions at the cusp zero using the explicit two-component transformation of Bringmann and Nazaroglu. For the underlying double periods we also identify the finite-jet ranks for which the commutator test is exact.
\end{abstract}
\maketitle

\section{The relative rank}
Put $q=e^{2\pi i\tau}$ and $\theta=q\,d/dq$. Write $h_{3,\nu}$ and $f_{3,\nu}=h_{3,\nu}/\eta^9$ as in \cite[eqs.~(1.4)--(1.6)]{BN}. These are the rank-three numerators and partition functions on $\mathbb{CP}^2$, with $\nu=0,1,-1$ and $h_{3,-1}=h_{3,1}$. Manschot identified the iterated modular integral in their anomaly \cite{M}. Mock depth alone does not decide differential independence. For example, the shuffle product of two single Eichler integrals has a double-integral presentation and already belongs to the field of single integrals.

Shuffle algebras also describe ordinary iterated integrals of quasimodular forms \cite{Matthes}. In those integrals differentiation at the endpoint removes a letter. In the Vafa--Witten period below the spectral variable occurs in both integration kernels. Its derivatives retain the ordered pair with a multiplier given by its total frequency.

Let $\K$ be the differential field generated over $\C(q^s:s\in\Q)$ by weakly holomorphic modular forms and quasimodular forms, and by all components of the holomorphic parts of harmonic weak Maass forms of half-integral or integral weight, with finite principal parts and shadows holomorphic at every cusp. The groups have finite index in the metaplectic modular group and the representations have finite image. Write $\widehat h=h+h^-$ and use the shadow
$g=2iy^k\overline{\partial_{\bar\tau}\widehat h}$, $y=\Im\tau$
(cf.\ \cite[\S3]{BF}). For each positive frequency of $g$ use the
decaying incomplete-gamma primitive specified below, with no holomorphic
summand. For its constant $c$ put $\bar c\,y^{1-k}/(1-k)$ in $h^-$,
or $\bar c\log y$ for $k=1$. All holomorphic Fourier terms, including
the free constant, belong to $h$. The field includes arbitrary differential rational expressions in these generators. Algebraic independence of every finite list of jets is with respect to meromorphic identities on the upper half-plane.
\begin{theorem}\label{main}
For every $r\ge0$ the $2(r+1)$ functions $\theta^j h_{3,\nu}$, $\nu=0,1$, $0\le j\le r$, are algebraically independent over $\K$. The three physical partition functions have relative differential transcendence degree two over $\K$.
\end{theorem}

We use two independent formal parameters to extract ordered coefficients of a single lateral jump. They define differential substitutions after scalar extension. There is no assumption that two physical paths can be independently selected for any given ordered pair of frequencies. A scalar monodromy that only translates a primitive by a constant would leave all its positive derivatives fixed. Two infinite families of frequencies do the additional work here.

\section{Transfer formula at a fixed cusp}
Set $\tau=iu$, $v=1/u$, $z=1+v$ for $u>0$, and $D=d/dz$. Along this ray $\theta=(z-1)^2D/(2\pi)$. Truncate or recover either set of jets by an invertible triangular change over rational functions of $z$. Define
\[
 \vartheta_s(it)=\sum_{n\in s+\Z}e^{-2\pi n^2t},\quad
 A_{\nu\alpha}(y)=\vartheta_{(2\nu+3\alpha)/6}(3iy),\quad
 B_\alpha(y)=\vartheta_{\alpha/2}(iy)\quad(\alpha=0,1).
\]
Write $I_{\nu\alpha}=\int_0^\infty A_{\nu\alpha}(y)(v+y)^{-3/2}\dif y$ and
\[
 I^{(2)}_\nu=\sum_{\alpha=0,1}\int_{0\le y\le w}
 \frac{A_{\nu\alpha}(y)B_\alpha(w)}{(v+y)^{3/2}(v+w)^{3/2}}\dif y\dif w .
\]
Let $\mathbf h=(h_{3,0},h_{3,1})^t$, $h_\alpha$ the two class number series of \cite[eqs.~(1.1)--(1.2)]{BN}, and $\mathbf I^{(2)}=(I^{(2)}_0,I^{(2)}_1)^t$. Then the holomorphic transformation law reads
\begin{equation}\label{physical}
 u^3\mathbf h(iu)=
 K\left[\mathbf h(iv)+\frac{9\sqrt3}{2\sqrt2\pi}
 \left(\sum_{\alpha}h_\alpha(iv)I_{\nu\alpha}\right)_{\nu=0,1}
 +\frac{9\sqrt3}{16\pi^2}\mathbf I^{(2)}\right],
 \qquad K=\frac1{\sqrt3}\begin{pmatrix}1&2\\1&-1\end{pmatrix}.
\end{equation}
Indeed put $S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ in \cite[Lemma~3.1]{BN}. The onefold differential gives $i\dif y$ and the double differential gives $-\dif y\dif w$. The finite Fourier matrix on $\Z/3\Z$ acts on the even components by $K$, where $K^2=I$. Multiplication by $\eta(iv)^9=u^{9/2}\eta(iu)^9$ gives \eqref{physical}. In particular the coefficient of the ordered integral is nonzero even after eta normalization and the two fluxes undergo an invertible change.

Split $I^{(2)}$ at height one. On $0\le y\le w\le1$ each theta is $O(1+y^{-1/2})$ in its own variable, and the power kernels have convergent expansions in $u$ for $|u|<1$ after extracting the prefactor. The integral gives a convergent germ. On $0\le y\le1\le w$ the integral factors into a short germ and a single long integral. Split the onefold integrals in the same way. On $1\le y\le w$ expand in Fourier modes and put $s=y-1,t=w-1$. Define
\begin{align}
 J_a^{(k)}(z)&=\int_0^\infty e^{-as}(z+s)^{-k}\dif s,\qquad J_a=J_a^{(3/2)},\nonumber\\
 J_{ab}(z)&=\int_{0\le s\le t} e^{-as-bt}(z+s)^{-3/2}(z+t)^{-3/2}\dif s\dif t.\label{kernel}
\end{align}
Zero modes reduce to singles: $J_0=2z^{-1/2}$, $J_{a0}=2J_a^{(2)}$, $J_{0a}=J_0J_a-J_{a0}$, and $J_{00}=J_0^2/2$. The remaining terms are
\[
 V_\nu=\sum_{a,b>0}P_\nu(a,b)J_{ab},\qquad
 P_\nu(a,b)=\sum_\alpha p_{\nu\alpha}(a)\,q_\alpha(b),
\]
where $p,q_\alpha$ are the positive mode multiplicities of $A,B$ times $e^{-a},e^{-b}$, respectively. The symbol $q_\alpha(b)$ denotes a coefficient, distinct from the nome $q$. All rates are in $(2\pi/12)\Z_{>0}$.

\section{The single periods at this cusp}\label{lower}
Let $\B$ denote convergent Laurent--Puiseux germs in $1/z$ with polynomial logarithms (and take fractions when needed). For a lattice $g\Z$ with $g=2\pi/L$, $L$ a positive integer, put $U_{p,k}=\sum_{a>0}p(a)J_a^{(k)}$, where $|p(a)|\le C e^{-\epsilon a}$ for some $C,\epsilon>0$. We allow integer and half-integer $k$, finite products, sums and $D$-derivatives, and all refinements of the lattice. Write $F$ for the resulting differential field of formal asymptotic series generated by $\B$ and the singles. Each finite expression uses one lattice. Let $Q_L=e^{-g(z-1)}$. We adjoin as separate coefficients the convergent Laurent germs in $Q_L$ with finite principal part.

\begin{lemma}\label{lowerlemma}
At the fixed cusp $\tau=iu$ each member of $\K$ is a fraction of finite sums of products of positive-direction realizations of these lower germs and convergent Laurent series in $Q_L$, for some $L$.
\end{lemma}
\begin{proof}
For a completion $\widehat h$ of weight $k$, take $\widehat h^*=\widehat h|_k\widetilde S^{-1}$, choosing the lifts consistently. It is harmonic for the conjugate subgroup, with finite principal part, finite local monodromy and holomorphic shadow $g^*$. Denote the original shadow by $g$. Then
$\widehat h(iu)=(iu)^{-k}\widehat h^*(i/u)$ and
$g(it)=(it)^{k-2}g^*(i/t)$.
There is no requirement that $S$ fix the starting component.

For clarity, the positive Fourier part of the canonical nonholomorphic primitive at $iu$ is a constant times
\[
 \int_u^\infty \overline{(g(it)-c)}(t+u)^{-k}\dif t,
\]
with $c$ the constant term of $g$. The factor is $-2^{k-1}$. Indeed at $\tau=x+iu$ replace $g(it)$
by $g(x+it)$ in the integral. Differentiating in $\bar\tau$ and
integrating the $x$ derivative by parts gives $-i(2u)^{-k}$
times $\overline{g(\tau)-c}$ before multiplication by this factor,
as required by the shadow convention. Split at $t=1$. The upper interval gives a convergent germ for $|u|<1$. In the lower interval substitute $t=1/y$ and transform $g$. The transformed nonconstant part runs from $1$ to $1/u$. Its kernel, after pulling out the weight, is $(y+1/u)^{-k}$. In the equation for $h(iu)$ it joins the integral from $1/u$ to infinity in $(iu)^{-k}(h^*)^-(i/u)$ with the same sign: the identity $(i u)^k(i y)^{2-k}=-u^k y^{2-k}$ accounts for the minus sign on moving $h^-(iu)$ to the other side. Thus the sole long contribution is a fixed Puiseux factor times
\[
 \int_1^\infty\overline{(g^*(iy)-c^*)}(v+y)^{-k}\dif y.
\]
The constants $c,c^*$ need not agree. Their terms integrate powers of $t+u$ or $y+v$ on finite intervals, together with the elementary zero modes in the two primitives. These all belong to $\B$, including logarithms when $k=1$. At a finite cusp width $L$ the Fourier expansion of $g^*(iy)-c^*$ converges absolutely at height $1/2$, so at height $y=1+s$ ($s\ge0$) the shifted weights $p^*(a)=\overline{a_n^*}e^{-a}$ ($a=2\pi n/L$) satisfy $|p^*(a)|\le (\sup_n |a_n^*|e^{-a/2})e^{-a/2}\le C e^{-a/2}$, supplying the required exponential cutoff. The holomorphic $(h^*)(iv)$ has a convergent Laurent series in $Q_L$. For $k$ a nonpositive integer the long kernel is a polynomial and gives a convergent germ directly. Weakly holomorphic modular and quasimodular coefficients have finite slash expansions with Laurent Fourier coefficients and elementary powers at this cusp (every weakly holomorphic quasimodular form is generated over weakly holomorphic modular forms by $E_2$, whose $S$-transformation $E_2(iu)=-(z-1)^2E_2(iv)+\frac{6}{\pi}(z-1)$ lies directly in the algebra generated over $\B$ by convergent Laurent series in $Q_L$). To see the generation assertion, restrict to the finite-index
kernel of the representation. For a scalar component of depth $d$
the top coefficient of the slash polynomial in $c_\gamma/(c_\gamma\tau+d_\gamma)$
transforms modularly with weight $k-2d$ by composition.
Subtract that coefficient times $(\pi i E_2/6)^d$ to lower the depth
and iterate. The subtraction preserves finite principal parts.
Finally $q^s=e^{-2\pi s/(z-1)}$ is a convergent germ. Products and derivatives preserve the assertion, and each nonzero denominator can be cleared in any finite identity.
\end{proof}

\section{Lateral jumps and their action on all relations}
For $a,b>0$ the Laplace densities of $J_a$ and $J_{ab}$ in $z$ are
\begin{equation}\label{borel}
 \rho_a(\xi)=\frac{\sqrt\xi}{\Gamma(3/2)(a+\xi)},\qquad
 \rho_{ab}(\xi)=\frac{4(b+\xi/2-\sqrt b\sqrt{b+\xi})}{a+b+\xi}.
\end{equation}
Indeed the gamma integrals for the two powers in \eqref{kernel} leave a denominator $(b+w)(a+b+\xi)$, $0\le w\le\xi$. The remaining integral of $\sqrt{w(\xi-w)}/(b+w)$ equals $\pi(b+\xi/2-\sqrt{b(b+\xi)})$ by $w=\xi(1-\cos t)/2$. For real positive $z$ everything is absolutely integrable. The expression on the right extends the germs in the indicated Borel variable.

Fix $0<\delta_1<\delta_2<\pi/2$ and take the two open intervals of Laplace directions $I^+=(\pi-\delta_2,\pi-\delta_1)$ and $I^-=(\pi+\delta_1,\pi+\delta_2)$ flanking angle $\pi$. Their Laplace integrals define analytic sums $J^+$ and $J^-$ on the respective $z$-sectors $S^+=(-\frac{3\pi}{2}+\delta_1,-\frac{\pi}{2}+\delta_2)$ and $S^-=(-\frac{3\pi}{2}-\delta_2,-\frac{\pi}{2}-\delta_1)$, each of opening $\pi+(\delta_2-\delta_1)>\pi$ and overlapping on $(-\frac{3\pi}{2}+\delta_1,-\frac{\pi}{2}-\delta_1)\ni-\pi$. Continuing the fractional powers at the Borel origin continuously in the angle so that $\arg(z\xi)=\mp\delta\in(-\frac{\pi}{2},\frac{\pi}{2})$ at $\arg z=-\pi$ selects the identical determination of $z^{-1/2}$ and $\log z$ on both sides. Residues give $J_b^+-J_b^-=d_b e^{bz}$ with $d_b=d\sqrt b$ and a fixed nonzero $d$ (explicitly $d=-4\sqrt{\pi}$ for the orientation $I^\pm$ above). Direct differentiation of the translated integrals gives
\[
 (D-a)J_a=-z^{-3/2},\qquad(D-a-b)J_{ab}=-z^{-3/2}J_b.
\]
Consequently
\begin{equation}\label{bridge}
 J_{ab}^+-J_{ab}^-=d_b e^{bz}J_a^-+c_{ab} e^{(a+b)z}.
\end{equation}
Subtract the particular solution and solve the remaining homogeneous equation. The constant obeys $|c_{ab}|\le C(a+b)$ uniformly: in \eqref{borel} the difference across the square-root cut is a constant times $\sqrt b\,\rho_a(\xi+b)$, using the continued power on that cut. Deforming the Laplace contour leaves only the direct pole. On its two sheets the residues are $2(b-a)\pm4i\sqrt{ab}$, both of modulus $2(a+b)$, and a change of bypass of the shifted single pole costs at most a constant times $\sqrt{ab}$ (in the orientation $I^\pm$ above, $c_{ab}=8\pi\sqrt{ab}+4\pi i(b-a)$, with $|c_{ab}|=4\pi(a+b)$ and shuffle consistency $c_{ab}+c_{ba}=d_a d_b$).

The corresponding single-letter density at $k>0$ is
$\xi^{k-1}/(\Gamma(k)(a+\xi))$. Its jump is a scalar constant times $a^{k-1}e^{az}$. For $k\le0$ use $aJ_a^{(k)}=z^{-k}-kJ_a^{(k+1)}$ a finite number of times. This proves scalar translation for every single. Convergent germs and the chosen logarithm have identical lateral realizations.

Write $U_p=U_{p,3/2}$ and $A_p(T)=\sum_{a>0}p(a)d_aT^{a/g}$; use $B_q$ for the same expression for an inner sequence. Let $DT=gT$. The substitutions dictated by \eqref{bridge} are
\begin{align}
 \sigma_T(U_p)&=U_p+A_p(T),\nonumber\\
 \sigma_T(V_\nu)&=V_\nu+\sum_\alpha B_{q_\alpha}(T) U_{p_{\nu\alpha}}+C_\nu(T).
 \label{triangular}
\end{align}
Here $C_\nu(T)=\sum_{a,b}P_\nu(a,b)c_{ab}T^{(a+b)/g}$. Singles of other weights receive the scalar shifts just calculated. Extend by $D$.

\begin{lemma}\label{lifting}
These prescriptions descend to the differential ring of the actual formal expansions, fixing $\B$, and extend uniquely to $T$-adically continuous automorphisms of the formal power series ring $K_0[[T]]$, where $K_0$ is the fraction field of that differential ring (and likewise to $(S,T)$-adically continuous automorphisms of the symmetric power series ring $K_0[[S,T]]$ for independent variables $S,T$). Refining $g$ is compatible with the substitution $T_{L}=T_{mL}^{m}$.
\end{lemma}
\begin{proof}
First clear the finitely many denominators in $\B$ so as to work with polynomials in the generators, their jets, and convergent Laurent--Puiseux germs with polynomial logarithms. The Laplace sums on either open interval $I^\pm$ are algebra homomorphisms on summable expansions and commute with $D$ \cite{Sauzin}. Here summability can also be checked directly: on closed subintervals away from the negative real ray $|a+\xi|\ge c(a+|\xi|)$ and likewise for $b$ and $a+b$. Formula \eqref{borel} has polynomial bounds uniform up to polynomial factors in $a,b$, including a fixed disk around the origin after removing the common Puiseux power. Fourier cutoffs sum these bounds, also after any finite number of derivatives. In particular $z^{1/2}J_a^{(1/2)}$ has an integral-power Gevrey-one
expansion. The density singularity $\xi^{-1/2}$ is integrable and the
geometric expansion of $(a+\xi)^{-1}$ has integrated remainder bounded
on proper subsectors by a constant times $C^n\Gamma(n+1/2)|z|^{-n}$
after this normalization. Since $a\ge g>0$, each division by $a$ in
the reduction for $k\le0$ preserves exponential decay of the weights.
Angle variation gives Gevrey-one asymptotics on the sectors $S^\pm$ of opening $\pi+(\delta_2-\delta_1)>\pi$ for each lateral choice. Pulling out a common power $z^{M_0}$ decomposes any finite combination as $z^{-M_0}F^\pm(z)=\sum_{r=0}^{N-1}\sum_{j=0}^{J}z^{-r/N}(\log z)^j A^\pm_{r,j}(z)$ with each $A^\pm_{r,j}$ pure Gevrey-one on $S^\pm$; lexicographic separation of the finitely many fractional and logarithmic grades followed by Watson uniqueness on opening greater than $\pi$ therefore preserves uniqueness. In particular a formally zero polynomial has identically zero lateral sums on both sides. The same facts hold on the positive sector.

For such a relation insert \eqref{bridge} in its plus sum and collect exponentials on $z=-x$, $x$ large. The resulting identity is $\sum_{n\ge0}e^{-ngx}F_n^-(-x)=0$. Each $F_n^-$ is the minus sum of the corresponding formal coefficient after \eqref{triangular}. For the fixed relation, all $F_n^-$ are combinations of a \emph{fixed finite list} of monomials in minus jets and germs, with scalar multipliers bounded by $C^{n+1}$. The exponential cutoff and the bound on $c_{ab}$ give this for generators; differentiation contributes only powers of $ng$, and finite products preserve a geometric bound. Thus after the first $n$ coefficients vanish, the next coefficient is exponentially flat on this ray, up to a fixed polynomial in $x$ and $\log x$. Separating its finitely many fractional and logarithmic grades $z^{-M_0}F_n^-(z)=\sum_{r=0}^{N-1}\sum_{j=0}^{J}z^{-r/N}(\log z)^j A^-_{n;r,j}(z)$, exponential flatness along $\arg z=-\pi$ kills every formal expansion $\widehat A_{n;r,j}$ lexicographically, and Watson uniqueness on $S^-$ forces each $A^-_{n;r,j}\equiv0$, hence $F_n^-\equiv0$. Induction gives a formal relation at each power of $T$. This proves descent. Because $\bigcup_{N\ge1}\C((z^{-1/N}))[\log z]$ is an integral domain, the quotient ring of formal expansions is an integral domain; every nonzero element of its fraction field therefore has a nonzero (hence $T$-adically invertible) $T^0$-term under substitution. The resulting continuous endomorphism is the identity modulo $T$ and has an inverse by successive coefficient lifting. The formulas show compatibility under a common refinement.
\end{proof}

Use independent variables $S,T$ in the symmetric power series ring $K_0[[S,T]]$, with $DS=gS$ and both maps fixing the variables. Comparing $\sigma_S\sigma_T$ with $\sigma_T\sigma_S$ on $K_0[[S,T]]$ gives a central commutator. In one choice of order its translation on $V_\nu$ is
\begin{equation}\label{comm}
 G_\nu(S,T)=\sum_{a,b>0}d_a d_b\big(P_\nu(a,b)-P_\nu(b,a)\big)S^{a/g}T^{b/g}.
\end{equation}
In particular the unknown direct terms $C_\nu$ cancel, even when rates coincide. The commutator fixes every lower single, since its two shifts were scalar. It fixes $F$ pointwise, including all quotients and derivatives. Taking the directed union over the lattices gives compatible actions on the full lower period field at this one cusp. The restriction $S=T$ would make \eqref{comm} identically zero.

\section{An exact finite-jet rank for ordered periods}
The same proof identifies which cancellations are genuine lower-field relations. Consider finitely many $V_i$ as above with weights $P_i(a,b)=\sum_\alpha p_{i\alpha}(a)q_{i\alpha}(b)$, a finite sum of separated factors with exponential decay. For fixed $r$ form the matrix with countably many rows and finitely many columns
\[
 W_{(a,b),(i,j)}=(a+b)^j\big(P_i(a,b)-P_i(b,a)\big),\qquad 0\le j\le r.
\]
Its rank is the maximal rank of its finite submatrices.
\begin{proposition}\label{rank}
The ordinary transcendence degree of $F(D^j V_i:i,\ 0\le j\le r)$ over $F$ is $\operatorname{rank}_{\C} W$.
\end{proposition}
\begin{proof}
Choose a maximal family of independent columns. Were there an algebraic relation among the corresponding jets, choose one of least total degree, $R$. Its coefficients lie in $F$. Each integer iterate $m$ of the commutator replaces the argument vector $Z$ of $R$ by $Z+mG$, where the relevant entries of $G$ are $D^jG_i$ and are fixed by the commutator. The coefficient linear in $m$ gives
$\sum_{i,j}(\partial_{ij}R)(Z)D^jG_i=0$.
Extracting the ordered coefficient of $S^{a/g}T^{b/g}$ gives the corresponding row of $W$ times this gradient, up to the nonzero factor $d_ad_b$. A nonsingular constant minor forces all the partials to vanish at $Z$. In characteristic zero any nonconstant $R$ has a nonzero partial of smaller total degree, a contradiction.

Conversely, take a constant vector $(c_{ij})$ in the kernel. From the differential equation for $J_{ab}$, its $j$th derivative is $(a+b)^jJ_{ab}$ modulo terms of the form $(a+b)^l D^m(z^{-3/2}J_b)$. On summing with each separated weight these error terms belong to $F$: expand the polynomial in $a,b$, sum the outer moments, and use the resulting exponentially weighted singles. The remaining kernel
$P(a,b)=\sum_{ij}c_{ij}(a+b)^jP_i(a,b)$ is symmetric and still a finite sum of separated factors. Its contribution reduces by the shuffle integral:
\[
 \sum_{a,b}P(a,b)J_{ab}=\tfrac12\sum_{a,b}P(a,b)(J_{ab}+J_{ba})
 =\tfrac12\sum_{a,b}P(a,b)J_a J_b\in F.
\]
Every constant null vector therefore gives a linear relation modulo $F$. Column elimination gives the upper bound.
\end{proof}
This finite-order statement is about the specified period field. It distinguishes an isolated ordered pair, which adds at most one jet coordinate at all orders combined, from a family with infinitely many independently visible total rates. A symmetrized product or the square of a single has rank zero, even when its ordinary lateral jump is nonzero.

\section{The two fluxes}
In units of $2\pi$, the positive-frequency supports are as follows, with $j,k\in\Z$ and zero omitted.
\begin{center}
\begin{tabular}{ccccc}\toprule
$\nu$ & outer $\alpha=0$ & inner $\alpha=0$ & outer $\alpha=1$ & inner $\alpha=1$\\\midrule
$1$ & $(3j+1)^2/3$ & $k^2$ & $(6j+5)^2/12$ & $(k+1/2)^2$\\
$0$ & $3j^2$ & $k^2$ & $3(j+1/2)^2$ & $(k+1/2)^2$\\\bottomrule
\end{tabular}
\end{center}
For every $n\ge1$, consider $(a,b)/(2\pi)=(1/3,n^2)$ and $(3,n^2)$. The inner frequency $n^2$ always selects $\alpha=0$. Its multiplicity is two. The reversed contribution vanishes since neither $1/3$ nor $3$ is an integer square or a half-odd-integer square. At $a/(2\pi)=1/3$ only the first flux occurs, with one outer root, and at $3$ only the zeroth flux occurs, with two outer roots. Thus, stripping $e^{-a-b}$, the two rows of multiplicities in flux order $(0,1)$ are $(0,2)$ and $(4,0)$. For each $a$ take $n=1,\ldots,r+1$. After nonzero row rescalings and a row permutation the resulting minor of $W$ is the product of two Vandermonde determinants, each on $a+2\pi n^2$. Both are nonsingular for every $r$. Even the collision $1/3+9=16/3+4$ in the first flux does not merge ordered rows of \eqref{comm}. Proposition~\ref{rank} now gives full independence for the two period jets.

\begin{lemma}\label{Qlemma}
On the positive ray the field obtained by adjoining the convergent Laurent series in $Q_L$ to the finite expressions in the lower periods and $V_0,V_1$ embeds by expansion in a \emph{separate} Laurent variable $Q_L$, with coefficients in the field of their formal period expansions. The map commutes with $D$ for $DQ_L=-gQ_L$.
\end{lemma}
\begin{proof}
Clear denominators first. Expand the finitely many convergent Fourier factors in an expression and collect terms $\sum_{m\ge m_0}Q_L^m F_m^{\mathrm{pos}}(z)$. Each $F_m^{\mathrm{pos}}$ is in the span of a fixed finite list of positive-sector sums of period monomials and lower germs. Cauchy's coefficient estimate, also after finitely many derivatives, bounds the scalar multipliers by $C^{|m|+1}$. For fixed $m_0$ the tail after division by $Q_L^{m_0}$ is bounded on that ray by
$C_{m_0}P(z,\log z)|Q_L|/(1-C|Q_L|)$ for $C|Q_L|<1$, with $P$ a fixed polynomial bound for the finite list. Thus if the expression vanishes, its first coefficient is exponentially flat. Varying the Laplace direction in $(-\pi,\pi)$ gives Gevrey-one
bounds for the integral-power factors on proper subsectors of
$|\arg z|<3\pi/2$ on the log cover at infinity. Separate fractional
powers and log degrees as in Section~4. Flatness on the positive ray
forces each formal expansion to vanish in that order, and Watson
uniqueness on a subsector of opening greater than $\pi$ then kills
each factor. Removing it and proceeding inductively gives zero in every degree. Conversely a formally zero coefficient has identically zero positive-sector sum. This proves a well-defined injection on the ring of functions and hence its fraction field. All maps are compatible on refinement $Q_L=Q_{mL}^m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The lower field at the cusp embeds in $F((Q_L))$ on each finite subsystem by Lemmas~\ref{lowerlemma} and~\ref{Qlemma}. The higher-cusp functions $h_{3,\nu}(iv)$ in \eqref{physical} are themselves convergent Laurent series in $Q_L$ after refining the width. They may therefore be used as fixed scalar series in this embedding. In a polynomial in the period jets with coefficients in $F((Q_L))$, the first nonzero $Q_L$-coefficient $R_{m_0}$ cannot vanish at those jets: trivially if $R_{m_0}\in F^\times$ is constant in the jets, and by Proposition~\ref{rank} and the flux minor otherwise. The commutator can equivalently be applied coefficientwise, fixing $Q_L$. This constructs a single compatible formal action fixing the whole cusp image of $\K$.

By the height-one split and \eqref{physical}, $\mathbf h(iu)$ is an invertible linear function of $(V_0,V_1)^t$ over the enlarged lower field: its matrix is $9\sqrt3\,u^{-3}K/(16\pi^2)$, and the remaining terms are lower. Differentiating up to order $r$ gives a block triangular change with invertible diagonal. The analogous change between $D$ and $\theta$ is invertible. Every nonzero alleged physical relation thus gives a nonzero relation among the period jets over the enlarged lower field, which has just been excluded. Finally $\eta$ and its reciprocal are in $\K$ and $f_{3,-1}=f_{3,1}$. This proves both assertions.
\end{proof}
The injectivity assertion uses directional summability for the coefficient algebra. For example, adding the flat function $e^{-gz}$ to the positive-sector coefficient algebra while mapping it to its zero power expansion would already kill a nonzero analytic function. Keeping $Q_L$ independent while forming the commutator avoids that failure. In particular the analytic substitutions $T=e^{gz}$ and $Q_L=e^{-g(z-1)}$ would give $TQ_L=e^g$. Extracting the positive-sector Fourier coefficients precedes adjoining the independent lateral variables. The commutator fixes $Q_L$ as an automorphism, while the derivation still satisfies $DQ_L=-gQ_L$.

\begin{corollary}
The two sums $C_\nu=\sum_{\alpha\bmod2}H_{(1,3),(\alpha,2\nu+3\alpha)}$ of the coupled Eisenstein series of Bringmann and Nazaroglu, $\nu=0,1$, are jointly differentially independent over $\K$.
\end{corollary}
\begin{proof}
Equation (8.3) of \cite{coupling} gives $8h_{3,\nu}=C_\nu+
\sum_{\alpha\bmod2} f_{1,\alpha} f_{3,2\nu+3\alpha}-\Theta_\nu^{[E_6]}/9$, in the notation of that paper. Its theta coefficient is $-1/72$
before multiplication by eight. Here the $f$ factors denote the
auxiliary series of \cite{coupling}, distinct from our partition
functions. Each factor $f_{1,\alpha}$ and $f_{3,2\nu+3\alpha}$ is a depth-one mock modular form with holomorphic unary theta shadow and finite principal parts at all cusps, so the products lie in $\K$, and the last term is modular. Thus adjoining the respective pairs gives the same differential field.
\end{proof}

\section*{Numerical controls and provenance}
The accompanying program evaluates \eqref{physical} at $u=0.94$ and $1.07$ from the printed coefficients in \cite[eqs.~(1.1),(1.2),(1.4),(1.5)]{BN}, using Gaussian quadrature on a compact interval and Poisson summation near the lower endpoint. The largest absolute residual over the two fluxes and both points is $2.2\times10^{-16}$ in double precision. Interchanging the inner and outer order gives residuals between $0.0368$ and $0.0608$; deleting the double integral gives residuals between $0.0736$ and $0.341$. An independent program compares \eqref{borel} with the original iterated time integral, checks the lateral bridge at two points and enumerates both families of ordered frequencies. These calculations test constants, order and implementation conventions. A further control differentiates both sides through order three at $v=1.5,2,2.75,1.7+0.6i,2.2-0.8i$ using 72 Fourier coefficients and differentiation under both integrals. The largest absolute residual is below $2.5\times10^{-15}$. Holding the far-cusp Fourier factors constant when differentiating produces discrepancies of $2.4\times10^{-6}$ to $8.6\times10^{-2}$ (maximum over the two components for each test). The unbounded jet order in the theorem uses the exact minor and the two descent lemmas.

Two companion Lean~4 modules, \texttt{DepthTwoCommutator} and \texttt{VafaWittenWitnesses}, formalize the triangular commutator, the arithmetic multiplicities in both flux sectors and the block determinant at every jet order. Both sources are in the repository under
\path{papers/cubic_theta_stokes/lean/PakStokes/AllD/} with suffix
\texttt{.lean}. Their elimination theorem assumes that the evaluated gradient of a minimal relation is annihilated by the witness rows. The descent to actual period relations in Section~4 and the transfer to the physical series in Section~6 supply this analytic hypothesis.

This research preprint used AI assistance in proof development, adversarial checks, computation and drafting. Its analytic arguments are presented for independent specialist review.

\end{document}